\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{tikz,xcolor}
\usetikzlibrary{positioning,arrows.meta}
\definecolor{ink}{HTML}{153F53}
\definecolor{sea}{HTML}{006D70}
\definecolor{rust}{HTML}{AC4922}
\usepackage[colorlinks,linkcolor=ink,citecolor=sea,urlcolor=sea]{hyperref}
\usepackage{bookmark}
\usepackage{needspace}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\hypersetup{pdftitle={Covering Spanning Trees by Pairs of Incident Edges},pdfauthor={Saman Farhat}}
\newcommand{\PP}{\mathcal P}
\newcommand{\QQ}{\mathcal Q}
\newcommand{\coNP}{\mathsf{coNP}}
\newcommand{\Sig}{\Sigma_2^{\mathsf P}}

\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage{unified-manuscript}
\AtBeginDocument{\setlength{\headwidth}{\textwidth}}
\renewcommand{\sfManuscriptRunningTitle}{Covering Spanning Trees by Pairs of Incident Edges}
\renewcommand{\sfDisclosureText}{AI tools assisted in preparing this manuscript. The author takes responsibility for its content.}
\AtBeginDocument{\hypersetup{pdftitle={Covering Spanning Trees by Pairs of Incident Edges},pdfauthor={Saman Farhat}}}
\begin{document}
\sfManuscriptTitle{Covering Spanning Trees by Pairs of Incident Edges}{Saman Farhat}

\begin{abstract}
A list of pairs of incident edges covers a finite connected simple
graph if every spanning tree avoids both edges of some listed
pair. If no edge occurs twice, coverage can be checked in polynomial time. We prove that
verification is $\coNP$-complete even when each pair shares an
edge with exactly one other pair. Under the same restriction it
is $\Sig$-complete to decide whether at most $K$ listed pairs
suffice to cover the graph. This selection problem remains hard
even when the full list is guaranteed to cover. Both hardness
results hold on complete graphs and, separately, on graphs of
treewidth two. On each class, the results extend to lists of
stars consisting of any fixed number $q\ge2$ of edges at a common
vertex. Each tree must then avoid all the edges of some listed star.
\end{abstract}

\section{Which pairs can we discard?}

Suppose a network has a direct edge between every two of its
five vertices $z,1,2,3,4$. At vertex $1$ mark the three edges
to $2,3,4$. Any two marked edges may fail together. A spanning
tree survives a failure if both failed edges lie outside the tree.
The four edges at $z$ form a spanning tree that survives every
listed failure. The four edges at $1$ form one that survives none.

We ask whether \emph{every} spanning tree survives at least one
failure on a given list. If so, how many entries do we have to
keep? Add the analogous pairs at $2,3,4$, still using only
edges between numbered vertices. The resulting twelve pairs
work, and the shortest list we can keep has six entries.

Each entry represents the set of trees that survive the failure.
Choosing entries is a set cover problem in which the graph
describes the universe of trees implicitly. This makes even
the first question interesting. A single tree using an edge
from every entry would disprove coverage.

\subsection{Rows and trees}

Let the \emph{host} $G=(V,E)$ be a finite connected simple graph
on at least two vertices. Write $uv$ for the edge with ends $u,v$.
We identify a spanning tree with its edge set and denote the
set of all spanning trees by $\mathcal T(G)$.

Fix an integer $q\ge2$. Each entry, or \emph{row} $B$, is a set
of $q$ edges. We say that $B$ \emph{covers} a tree $T$ when $T$
\emph{avoids} $B$, that is, when $B\cap T=\varnothing$. An edge
set \emph{meets} $B$ if it contains at least one edge of $B$.
In a \emph{star row} the edges have a common endpoint, the
\emph{centre}. At $q=2$ the star rows are precisely the pairs
of incident edges.

A \emph{catalogue} $\PP$ is a nonempty list of distinct rows.
A sublist $\QQ\subseteq\PP$ \emph{covers} $G$ if
\begin{equation}\label{covers}
  \text{for every }T\in\mathcal T(G)
  \text{ there is a } B\in\QQ \text{ such that } B\cap T=\varnothing .
\end{equation}
We choose $\QQ$ once for all trees. Only the row $B$ may depend
on $T$. Equivalently, $\QQ$ fails to cover if one tree meets
every row of $\QQ$. We say that the list \emph{misses} this tree.

\subsection{Changing rows}

We may want to change rows while keeping the current tree intact.
Place a blocker on each edge of a row. A \emph{motion} from $B$
to $C$ is a bijection sending each edge of $B$ to a different
edge in $C$ with a common endpoint. Blockers move simultaneously,
so they may swap. A row is \emph{movable} if it admits a motion
to itself. A cyclic shift works for any star row.

Write $G-X$ for deletion of the edges in $X$, keeping every
vertex. Distinct rows $B,C$ are \emph{linked} if there is a
motion from $B$ to $C$ and $G-(B\cup C)$ is connected. The second
condition gives a spanning tree avoiding both rows. We can change
rows at that tree. The \emph{link graph} has the rows as vertices
and the links as edges. Motions have inverses, so it is undirected.

A catalogue is \emph{valid} if every row is movable, each $G-B$
is connected and the link graph is connected. A \emph{start}
consists of a row $B_0\in\PP$ and a spanning tree $T_0$ avoiding
$B_0$.

\subsection{The two decision problems}

We are given $G$, a valid catalogue $\PP$ listed explicitly and
a start $(B_0,T_0)$. We reject malformed inputs.
\begin{description}
\item[Verification.] Does $\PP$ cover $G$?
\item[Selection.] Given also a nonnegative integer $K$ in binary,
is there a sublist $\QQ$ of at most $K$ rows that covers $G$,
contains $B_0$ and induces a connected link graph?
\end{description}
We also consider selection with either or both of the last two
conditions removed. In all four versions the full catalogue must
be valid and the start is supplied.

At $q=2$ the \emph{forcing graph} has the edges of $G$ as
vertices. Two are adjacent if they form a row. Thus rows are
edges of the forcing graph and vertices of the link graph.

We measure the structure of the host by its \emph{treewidth}.
A \emph{tree decomposition} is a tree of vertex sets called bags.
Each vertex occurs in a nonempty connected set of bags, and some
bag contains both ends of each edge. The treewidth is the least
possible maximum bag size minus one.

In $\mathsf{NP}$ the yes instances are exactly those admitting a
polynomial-length certificate checkable in polynomial time.
In $\coNP$ the same holds for no instances. In $\Sig$ an instance
is positive exactly when there exists a string for which a
polynomial-time test succeeds on every second string, both of
polynomial length. For selection, the first string chooses rows
and the second specifies a possible missed tree. Completeness
means membership in the class and a polynomial-time many-one
reduction from every problem in it. Such a reduction maps each
instance to one with the same answer.

\Needspace{8\baselineskip}
\begin{theorem}\label{main}
For every fixed $q\ge2$, verification is $\coNP$-complete and
selection is $\Sig$-complete. Both hardness statements hold for
star rows on complete graphs and, separately, on graphs of treewidth
two. In each construction a common spanning tree avoids the union
of all rows. For $q=2$, every nonisolated component of the forcing
graph can be required to be a path on three vertices.

Selection remains hard when the full catalogue is guaranteed to
cover $G$. We may independently omit either or both requirements
that the sublist contain $B_0$ and induce a connected link graph.
\end{theorem}

For pairs, the theorem allows us to group the rows in twos,
with one edge shared within each group and none shared between
groups. This restriction concerns the full list. Deleting a row
may shorten a path. For disjoint pairs verification is
polynomial~\cite[Theorem~10]{report}. The host bound is sharp
as well. A connected graph of treewidth at most one is a tree,
and deleting any nonempty row disconnects it.

The common tree in the theorem plays the role of the star at $z$
in the opening example. It survives every deletion needed to test
a link, yet its presence tells us little about coverage. Only
the selection reduction guarantees that the full list covers.

How can we control what happens when we shorten the list?
We use shared rows to encode truth values in a Boolean formula.
Each clause lists alternatives of which at least one must hold.
We give the clauses separate groups of rows, all of equal size.
A tree meeting the shared rows and an entire group must encode
an assignment satisfying that clause. Omit one row and the rest
of that group allows every assignment. By making a group larger than
all the shared rows together, we can read off the minimum number
of clauses needed for a contradiction from the size of a minimum
cover (equation~\eqref{round}).

\Needspace{10\baselineskip}
\subsection{Twelve pairs on five vertices}\label{small}

Return to the complete graph on $z,1,2,3,4$ and take all pairs
of incident edges among $1,2,3,4$. There are three pairs at each
numbered vertex. The star at $z$ avoids all twelve. Take this
star for $T_0$ and $B_0=\{12,14\}$ for the start row.

Here we can concentrate on coverage. The link graph is complete,
since $T_0$ survives every deletion and we can move between any
two rows. If the rows share an edge, send the other source edge
to the shared edge and the shared edge to the other target. For
disjoint rows, an edge has just one possible nonincident partner
on four vertices, namely its opposite edge. Thus each source can
reach at least one target and each target is reachable from at
least one source. With two edges on each side this gives a
bijection. A swap makes each row movable.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
  pt/.style={draw=ink,circle,minimum size=5.6mm,inner sep=0pt,fill=white}]
\begin{scope}
\coordinate (A) at (0,.86);
\coordinate (B) at (0,2.58);
\coordinate (C) at (-1.65,0);
\coordinate (D) at (1.65,0);
\draw[rust,line width=1.25pt,densely dashed] (B)--(C)--(D)--cycle;
\draw[sea,line width=1.45pt] (B)--(A)--(C) (A)--(D);
\foreach \v/\n in {A/1,B/2,C/3,D/4} \node[pt] at (\v) {$\n$};
\node at (0,-.65) {Two triples of edges};
\end{scope}
\begin{scope}[xshift=6.4cm]
\coordinate (Z) at (-2.7,1.22);
\coordinate (A) at (-1.45,1.22);
\coordinate (D) at (.05,0);
\coordinate (C) at (1.85,1.22);
\coordinate (B) at (.05,2.52);
\draw[rust,line width=1.25pt,densely dashed] (B)--(A)--(C);
\draw[ink,line width=1.45pt] (Z)--(A)--(D)--(C)--(B);
\foreach \v/\n in {Z/z,A/1,B/2,C/3,D/4} \node[pt] at (\v) {$\n$};
\node at (-.35,-.65) {A tree missed by five rows};
\end{scope}
\end{tikzpicture}
\caption{A cover by six pairs and the effect of deleting one.
On the left, take every pair of solid edges and every pair of
dashed edges. On the right, the solid path $z,1,4,3,2$ avoids
the dashed edges $12$ and $13$. The pair $\{12,13\}$ is the
only one of the six that covers this tree.}
\label{fig:six}
\end{figure}

\paragraph{Six rows suffice.}
Partition the six edges on $1,2,3,4$ into the star
$\{12,13,14\}$ and the triangle $\{23,24,34\}$.
Keep the three pairs from each triple (Figure~\ref{fig:six}).
A tree meeting all three pairs from a triple can omit at most one
edge of that triple. To meet all six rows it would therefore need
at least four edges on four vertices. Those edges would contain
a cycle. The six rows cover, and they include $B_0$.

Now discard $\{12,13\}$. The path $z,1,4,3,2$ meets the two
remaining star pairs at $14$ and meets all three triangle pairs
using $34$ and $23$. We have kept the start row and connectivity
but lost coverage.

\paragraph{Five rows never suffice.}
Another choice of five rows might cover this particular path.
To test all choices at once, take every path through $1,2,3,4$
and add $z1$ to it. Up to reversal there are $4!/2=12$ paths,
so we have twelve test trees.

How many of them can one row $\{ab,ac\}$ cover? Let $d$ be the
fourth numbered vertex. To avoid $ab$ and $ac$, the path on the
numbered vertices must have $a$ as an endpoint with neighbour $d$.
Starting at $a$ leaves exactly two orders, $a,d,b,c$ and $a,d,c,b$.
Thus each row covers two test trees. Five rows cover at most ten.

Verification answers yes for the full catalogue. Selection answers
no at $K=5$ and yes at $K=6$, with or without either optional
condition. Here the forcing graph has a larger component than
those in Theorem~\ref{main}.

\paragraph{Does one tree avoid every row?}
Neither property implies the other. The star at $z$ avoids the
single row $B_0$, yet $B_0$ misses the path in Figure~\ref{fig:six}.
Conversely, adjoin $\{z1,z2\}$ and $\{z3,z4\}$ to the twelve rows.
Coverage persists. The new rows link respectively to $\{13,23\}$
and $\{13,14\}$ by matching edges at their numbered ends. The
stars at $4$ and $2$, respectively, avoid the two unions. Thus the
enlarged catalogue is valid. Every edge now belongs to some row,
so no spanning tree avoids them all.

\section{How to certify failure}\label{sec:witnesses}

Delete $z1$ from the path in Figure~\ref{fig:six}. The remaining
edges still meet all five rows left after we discarded $\{12,13\}$.
We have lost the spanning tree, but we have kept all the evidence
we need. A \emph{forest} is an edge set containing no cycle.

\begin{lemma}\label{forest}
A list fails to cover $G$ if and only if there is a forest meeting
all its rows. The forest may be restricted to the union of the rows.
\end{lemma}
\begin{proof}
If a tree meets every row, deleting its edges outside the union of
the rows preserves every intersection and leaves a forest.

Conversely, put back any missing vertices as isolated vertices.
As long as the forest has more than one component, the connected
graph $G$ has an edge joining two of them. Adding that edge reduces
the number of components by one without creating a cycle. We end
with a spanning tree that still meets every row.
\end{proof}

\paragraph{Upper bounds.}
For fixed $q$ we can try all $q!$ bijections for each pair of
rows, including a row paired with itself. Connectivity tests
after the required deletions then give the link graph. Thus we
can check validity and the start, and reject malformed inputs,
in polynomial time. On a valid input a missed tree certifies a
negative answer, so verification belongs to $\coNP$.

For selection we guess one bit per row and check the budget
and any required start and connectivity conditions. Now take
an arbitrary bit vector indexed by $E$. Accept the vector if
it fails to specify a spanning tree or if the tree avoids a
chosen row. This takes polynomial time. Acceptance for every
vector is exactly~\eqref{covers}, giving membership in $\Sig$.

\subsection{Positive pairs and conflicts}

At $q=2$ the search for a missed tree has a familiar formulation.
Write $x_e=1$ if the tree uses edge $e$ and $x_e=0$ otherwise.
Meeting $\{e,f\}$ imposes the \emph{positive disjunctive constraint}
$x_e+x_f\ge1$ of Darmann et al.~\cite{darmann}. Their report states a hardness
result for forcing graphs consisting of three-vertex paths.
The reduction uses a bound on the weight of the
tree~\cite[Theorem~8]{report}. Corollary~\ref{positive} concerns
feasibility alone and requires $e$ and $f$ to meet in the host.

\begin{corollary}\label{positive}
Given pairs of incident edges, deciding whether some spanning tree
meets every pair is NP-complete, even with the host and forcing
graph restrictions of Theorem~\ref{main} at $q=2$.
\end{corollary}
\begin{proof}
A spanning tree meeting the given pairs is a polynomially checkable
certificate. The verification reduction in Section~\ref{budget}
produces valid instances on which such a tree exists exactly when
the input Boolean formula has a satisfying assignment. We may
therefore discard the start and ignore motions in this reduction.
\end{proof}

\paragraph{Disjoint rows.}
When no edge occurs twice, a forest meeting every row contains
one distinct representative edge per row. Keeping just these
representatives still gives a forest. Conversely, any acyclic
choice of representatives certifies failure by Lemma~\ref{forest}.

Both requirements on the chosen set are independence conditions.
A \emph{matroid} on a finite set specifies a family of independent
subsets. It contains the empty set and is closed under taking
subsets. Given two independent sets of different sizes, we can
add some element of the larger to the smaller, increasing its size
while preserving independence.
On the union of the rows, the \emph{graphic matroid} of $G$ takes
the forests as its independent sets. The \emph{partition matroid}
takes the sets using at most one edge per row. Both tests are
polynomial. By \emph{matroid intersection}~\cite{edmonds} we
can find a largest set independent in both matroids in polynomial
time~\cite[Theorem~41.4]{schrijver}. Its size equals the number
of rows exactly when a missed tree exists. This argument allows
rows of different sizes. For pairs, the algorithmic result is
already in the report~\cite[Theorem~10]{report}.

\paragraph{Overlapping pairs.}
One edge can now meet two rows. Consider the rows
$B=\{uv,uz\}$ and $C=\{uv,vz\}$ in Figure~\ref{picture}.
Taking $uv$ meets both. Omitting it forces $uz$ and $vz$.
Either way the forest connects $u$ to $v$. We will use these
two rows whenever we need such a connection at $q=2$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
v/.style={circle,draw,fill=white,inner sep=2pt},
e/.style={rounded corners=2pt,draw,inner sep=4pt}]
\draw[sea,very thick] (0,0)--(1.9,0);
\draw[ink,thick] (0,0)--(.95,1.1)--(1.9,0);
\node[v] at (0,0) {$u$}; \node[v] at (1.9,0) {$v$};
\node[v] at (.95,1.1) {$z$};
\draw[ink,thick] (3.5,.5)--(6.5,.5);
\node[e,fill=white] at (3.5,.5) {$uz$};
\node[e,fill=sea!10] at (5,.5) {$uv$};
\node[e,fill=white] at (6.5,.5) {$vz$};
\draw[ink,thick] (8.35,.5)--(10.75,.5);
\node[e,fill=white] at (8.35,.5) {$B$};
\node[e,fill=white] at (10.75,.5) {$C$};
\node at (.95,-.65) {Edges in the rows};
\node at (5,-.65) {Forcing graph};
\node at (9.55,-.65) {Link graph};
\end{tikzpicture}
\caption{The rows $B=\{uv,uz\}$ and $C=\{uv,vz\}$ form a path in
the forcing graph. The host has a spanning tree avoiding the
triangle (other edges omitted). The motion $uz\mapsto uv$,
$uv\mapsto vz$ therefore gives the link at right.}
\label{picture}
\end{figure}

A \emph{vertex cover} is a set of vertices containing an endpoint
of every edge. Since the vertices of the forcing graph stand for
host edges, the forest in Lemma~\ref{forest} is precisely a vertex
cover independent in the graphic matroid of $G$. This is a
special case of matroid-constrained vertex cover~\cite{huang},
where the aim is to maximize the weight of edges with a chosen
endpoint. Give every forcing edge weight one and ask whether the
entire weight can be covered.

\paragraph{Conflicts.}
The reverse inequality $x_e+x_f\le1$ forbids taking both edges.
Such a pair is a \emph{conflict}, or a \emph{forbidden transition}
if the edges are incident. The \emph{conflict graph} has one
vertex per host edge and one edge per conflict. We disregard
isolated vertices in describing its components.
Kant\'e, Laforest and Mom\`ege~\cite[Theorem~2]{kante} ask whether
a spanning tree respects all forbidden transitions. They show
that the test is polynomial for disjoint transitions and prove
NP-completeness when the components are three-vertex paths.
For general conflicts forming such paths, Barros et al.~\cite{barros}
prove NP-completeness of feasibility even on planar bipartite
hosts of maximum degree at most three.

This last result also has a consequence for positive pairs.
Fix a crossing-free drawing of a connected planar graph. Its
\emph{dual} has a vertex for each face and an edge $e^*$ joining
the faces on the two sides of each edge $e$. The duals of the
edges outside a spanning tree form a spanning tree of the dual,
and conversely~\cite{duality}. Thus a tree respects a conflict
$\{e,f\}$ exactly when the complementary dual tree meets
$\{e^*,f^*\}$. This gives unweighted hardness for general positive
pairs if we allow loops and parallel edges. The dual edges are
incident only when the original edges border a common face.
The argument gives no guarantee of incident pairs on a simple
host of treewidth two.

\paragraph{Selecting a cover.}
In connected set cover, one chooses sets that cover a given
universe and induce a connected subgraph of a graph on those
sets~\cite[Definitions~1 and~2]{connectedcover}. Here a row $B$
represents the spanning trees of $G-B$, and the link graph
specifies connectivity. The universe can grow exponentially with the
number of vertices. Attach $t$ triangles to the graph of
Section~\ref{small}, each sharing only $z$ with the rest of the
graph. Each old spanning tree has $3^t$ extensions, since we omit
one edge from each triangle. The same six rows cover them all.

Our selection problem has a counterpart for Boolean formulas.
We seek a small subcollection of clauses that no assignment can
satisfy simultaneously~\cite{liberatore,focke}. We return to this
question in Section~\ref{sec:clauses}. First we explain the
connectivity requirement.

\subsection{Why ask for a connected sublist?}

Fix a sublist containing $B_0$. We call it \emph{connected} if it
induces a connected link graph. Starting at $(B_0,T_0)$, let the
tree change at random. A state consists of the tree and the
blocker placement. They are compatible when the tree avoids
all occupied edges. Before each update we move all blockers.
A \emph{legal destination} is a retained row that the current tree
avoids and that we can reach by a motion from the current row. The current row itself
is legal by movability.

With probability $1/2$ the tree stays put. Otherwise we delete
a uniformly random tree edge and reconnect the two components
with an edge chosen uniformly among the unblocked edges between
them. The deleted edge is eligible. A \emph{stationary policy}
chooses a move using only the current state and fresh randomness.
The placement may include the blocker labels.

The companion manuscript~\cite[Lemma~2.1]{walk} gives the argument
for policies based on the occupied set and the tree. We include
the proof to show why blocker labels do not affect the conclusion
about trees.

\begin{proposition}\label{recurrence}
In any connected sublist containing the start row, a stationary policy
that gives positive probability to every legal retained destination
and uses only these destinations visits exactly the covered trees
infinitely often with probability one.
\end{proposition}
\begin{proof}
Fix a retained row $B$ and two trees avoiding it. We can pass
from the first tree to the second while keeping $B$ occupied.
Indeed, consider adding a missing edge of the target tree to the
current tree. The resulting cycle contains an edge outside the
target, since the target is acyclic. Delete that edge first. The
target edge now joins the two components and is unblocked, so
the random update can insert it. This exchange
has positive probability and gains one target edge. At every step
the policy gives positive probability to a motion back to $B$.

To follow a link from $B$ to $C$, use these exchanges to reach a
tree avoiding $B\cup C$. Move to $C$ and let the update leave the
tree unchanged. With positive probability we can thus follow
any path of links and then reach any tree avoiding the last row.
Every covered tree is consequently reachable from every compatible
state, regardless of the final order of the labels.

Fix one such target tree. For each state choose a finite sequence
reaching the target with positive probability. Even with labels
there are only finitely many states. Taking a common upper bound
$m\ge1$ on the lengths and a common lower bound $\epsilon>0$ on
the probabilities, we can reach the target within $m$ steps with
probability at least $\epsilon$ from any state. Conditional on
the state at the start of each block, the same bound applies.
After any given time, the probability of missing the target for
$j$ consecutive blocks is at most $(1-\epsilon)^j$, which tends
to zero. Apply this at every integer time and to each of the
finitely many targets. Conversely, every observed tree avoids
the row occupied at that time.
\end{proof}

\section{Encoding truth assignments by a forest}\label{sec:clauses}

For verification we want a forest meeting all rows exactly when
a given formula is satisfiable. For selection we must also know
which assignments remain possible after we discard some of the
rows for a clause.

A \emph{literal} is a Boolean variable or its negation. A
\emph{clause} is a disjunction of literals, and a formula in
\emph{conjunctive normal form} is a conjunction of clauses. An
assignment gives each variable a truth value. It satisfies the
formula if it makes at least one literal true in every clause.
A \emph{subformula} here is obtained by retaining any subset of
the clause positions. We start with nonempty clauses of at most
three literals. Repeat the last literal of a shorter clause until
there are three positions. Each position counts as a separate
occurrence, even when all three literals are the same.

We call a vertex \emph{private} if it is new and used only as
specified. We place two kinds of requirements on a forest. A
\emph{pair requirement} asks it to meet a specified pair of
incident edges. A \emph{connection} between $u$ and $v$ requires
it to contain $uv$ or a two-edge path from $u$ to $v$ through a
private vertex. We always allow the direct edge $uv$.
Section~\ref{rows} implements both requirements by star rows.

\subsection{Keeping different occurrences consistent}

Introduce vertices $o,h$ and require a connection between them.
We represent literals by edges at $o$.
The second vertex $h$ will let us lengthen the construction for
a clause without changing its meaning.

Give each occurrence of a variable a separate copy. For a copy
$X$, introduce two private vertices $t_X,f_X$ and require a
connection between them. Represent the two literals by the edges
\[
       L(X)=ot_X,\qquad L(\neg X)=of_X .
\]
A forest containing the connection cannot take both edges, since
they would close a cycle through $o$. We \emph{decode} the forest
by setting $X$ true if it contains $ot_X$ and false if it contains
$of_X$. If it contains neither, choose either value. Thus a
present edge certifies a true literal. At this stage, an absent edge
alone does not determine its literal's value.

Conversely, given values for all copies, take $oh$, every direct
edge $t_Xf_X$ and the edge of the true literal of each copy.
This is a forest, since each copy adds a two-edge path attached
only at $o$. We call it the \emph{assignment forest}.

We need the copies of each variable to agree. Reusing one literal
edge at many positions would give it large degree in the forcing
graph. Instead we adapt Tovey's cycle of
implications~\cite[p.~86]{tovey}. For a variable with $s\ge1$
occurrences, write $X_1,\ldots,X_s$ for its copies, keeping the
original sign at each position. Insert a spare copy $Y_i$ after
each $X_i$. The spare copies occur in no clause. Arrange the
copies in the cyclic order
\[
       X_1,Y_1,X_2,Y_2,\ldots,X_s,Y_s .
\]
Consider each successive pair of copies $U,V$, including the
step from $Y_s$ back to $X_1$. For each step require
\[
                         \{L(\neg U),L(V)\}.
\]
Meeting the pair makes $\neg U$ or $V$ true under every decoding,
so it enforces $U\Rightarrow V$. If any copy is true, truth
propagates around the entire cycle. Otherwise all copies are false.
Conversely, giving all copies the value of their variable makes
the assignment forest meet every implication pair.

Each copy occurs once as $U$ and once as $V$. Hence each literal
edge belongs to exactly one implication pair. In every such pair
one edge comes from a spare copy, so at most one of the two edges
can recur in a clause. We will use this observation in
Section~\ref{pathcase}.

\subsection{Four pairs for a clause}

Let $L_1,L_2,L_3$ be the literal edges for the three positions of
a clause after copying. Give the clause private vertices $a,b,d$
and call $oa,ob,od$ its \emph{spokes}. We pair each literal edge
with its spoke and add one pair joining the outer ends of the
spokes. The four requirements are
\begin{equation}\label{pairs}
 \{L_1,oa\},\qquad \{L_2,ob\},\qquad
 \{L_3,od\},\qquad \{ab,ad\}.
\end{equation}
Every absent literal edge forces its spoke. The last pair makes
it impossible for a forest to take all three spokes, as
Figure~\ref{fig:clause} shows.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.04,every node/.style={font=\small}]
\foreach \shift/\t in {0/0,5.9/1}{
\begin{scope}[xshift=\shift cm]
\coordinate (o) at (0,1.6);\coordinate (a) at (0,0);
\coordinate (b) at (-1.55,0);\coordinate (d) at (1.55,0);
\draw[sea,very thick] (o)--(b) (o)--(d);
\ifnum\t=0
\draw[sea,very thick] (o)--(a);
\draw[densely dashed,very thick,rust] (a)--(b) (a)--(d);
\node at (0,-.7) {All three literals false};
\else
\draw[sea,very thick] (a)--(b);
\draw[gray,dotted,thick] (o)--(a) (a)--(d);
\node at (0,-.7) {First literal true};
\fi
\foreach \v in {o,a,b,d}{\node[draw,circle,inner sep=1.7pt,fill=white] at (\v) {$\v$};}
\end{scope}}
\end{tikzpicture}
\caption{Solid edges belong to the forest. If all three literals
are false, the three spokes are forced and either dashed edge
would complete a triangle. If the first literal is true, we may
omit $oa$ and attach $a$ by $ab$. The dotted edges are unused.}
\label{fig:clause}
\end{figure}

\begin{lemma}\label{clause}
A forest satisfying the copy connections and implications and
meeting all four pairs in~\eqref{pairs} decodes to an assignment
satisfying the clause. Conversely, the assignment forest of any
satisfying assignment extends to meet the four pairs. If any one
pair is omitted, the assignment forest of every assignment to the
original variables extends to meet the remaining pairs.
\end{lemma}
\begin{proof}
If all three literals are false in a decoded assignment, none
of their edges is present. The first three pairs force $oa,ob,od$,
and either edge of the last pair closes a triangle. Thus at least
one literal is true.

For the converse, choose a true literal. Its edge already meets
its pair, so omit the corresponding spoke and keep the other two.
Add $ab$ if we omitted $oa$ or $ob$, and $ad$ if we omitted $od$.
These three edges form a tree on $o,a,b,d$ meeting the assignment
forest only at $o$.

If one of the first three pairs is missing, we can omit its spoke
and make the same choices whatever the assignment. If the fourth
pair is missing, take just the three spokes. Different clauses use
disjoint private vertices, so these extensions meet only at $o$.
\end{proof}

\subsection{Making one clause cost many rows}

A sublist could drop rows enforcing consistency and spend the
savings on more clauses. We therefore make one clause cost more
than all the shared rows together. We also need the last
assertion of Lemma~\ref{clause}. Losing even one row must
leave every assignment possible for that clause.

Choose an odd integer $D\ge3$. Replace the first pair
$\{r,s\}=\{L_1,oa\}$ by a chain of $D$ pairs with private
vertices $y_1,\ldots,y_{D-1}$. Put $v_i=o$ for odd $i$ and
$v_i=h$ for even $i$. For $1\le j<D$ set
\[
                A_j=v_j y_j,\qquad B_j=v_{j+1}y_j .
\]
Thus $A_j$ and $B_j$ attach the same vertex $y_j$ to opposite
ends of the required connection between $o$ and $h$. Place the
two edges in consecutive pairs, in the order
\begin{equation}\label{chain}
 \{r,A_1\},\quad
 \{B_{i-1},A_i\}\quad (2\le i<D),\quad
 \{B_{D-1},s\}.
\end{equation}
The $i$th pair has centre $v_i$. Since $D$ is odd, both end
pairs are centred at $o$, where $r$ and $s$ are incident.
At $D=3$ the chain is $\{r,oy_1\},\{hy_1,hy_2\},\{oy_2,s\}$.

\begin{lemma}\label{price}
Suppose a forest contains a path from $o$ to $h$ that avoids
$y_1,\ldots,y_{D-1}$. If it meets the full chain, it contains $r$
or $s$. Conversely, if the $y_j$ are unused, we can meet the full
chain by adding leaves whenever $r$ or $s$ is present. We can meet
any proper sublist by adding leaves even if neither is present.
\end{lemma}
\begin{proof}
For any $j$, taking both $A_j$ and $B_j$ would close a cycle
through the given path. If $r$ is absent, the first pair forces
$A_1$, ruling out $B_1$. The next pair then forces $A_2$.
Continuing along the chain forces every $A_j$, so the last pair
can be met only by $s$.

For the reverse direction, take all $B_j$ if $r$ is present,
or all $A_j$ if $s$ is present. If pair $i$ is missing, take
$A_j$ for $j<i$ and $B_j$ for $j\ge i$. These choices meet
the pairs before and after the omission, respectively, even
when $i=1$ or $i=D$. In each construction every $y_j$ is
attached by a single edge.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=2.48cm,y=1cm,every node/.style={font=\small},
  pair/.style={rounded corners=2pt,thick,draw=ink},
  pick/.style={fill=sea!14,draw=sea,rounded corners=2pt,minimum width=7mm,minimum height=6mm}]
\foreach \i/\a/\b in {0/r/A_1,1/B_1/A_2,2/B_2/A_3,3/B_3/A_4,4/B_4/s}{
  \begin{scope}[shift={(\i,0)}]
  \ifnum\i=2
    \draw[pair,rust,dashed] (-.38,-.41) rectangle (.38,.41);
    \node[rust] at (-.185,0) {$\a$}; \node[rust] at (.185,0) {$\b$};
  \else
    \draw[pair] (-.38,-.41) rectangle (.38,.41);
    \ifnum\i<2
      \node at (-.185,0) {$\a$};\node[pick] at (.185,0) {$\b$};
    \else
      \node[pick] at (-.185,0) {$\a$};\node at (.185,0) {$\b$};
    \fi
  \fi
  \end{scope}}
\foreach \i in {0,1,2,3}{
  \draw[thin,gray] (\i+.185,.42) to[bend left=60] (\i+.815,.42);}
\node[rust] at (2,-.77) {Pair 3 omitted};
\end{tikzpicture}
\caption{Breaking a chain of length five. Each box is a pair.
An arc joins $A_j$ and $B_j$. Together they would close a cycle
through $y_j$ and the existing path from $o$ to $h$. Once pair
3 is omitted, the shaded edges $A_1,A_2,B_3,B_4$ meet all
remaining pairs without $r$ or $s$.}
\label{fig:break}
\end{figure}

\paragraph{The rule for one group.}
The $D$ pairs of~\eqref{chain} and the last three pairs
of~\eqref{pairs} form a \emph{clause group} of size $L=D+3$.
With the connections and implications in place, a forest meeting
the whole group satisfies the original first pair by
Lemma~\ref{price}, so it decodes to an assignment satisfying the
clause by Lemma~\ref{clause}. Conversely, a satisfying assignment
lets us meet the four original pairs and then attach the chain
vertices as leaves.

Every proper sublist of the group admits an extension of every
assignment forest. If a chain pair is missing, use
Lemma~\ref{clause} with the first pair omitted and attach the
chain vertices as in Figure~\ref{fig:break}. If the chain is
intact, one of the other three pairs is missing. Apply
Lemma~\ref{clause} with that omission. The extension meets
$\{r,s\}$, so Lemma~\ref{price} completes the chain. Any further
omissions only remove requirements.

\section{Turning requirements into star rows}\label{rows}

Fix $q\ge2$. We want each pair in a clause group to cost exactly
one row, even when $q>2$. We can afford to use several rows for
a connection, since the number of connections is independent of
the chain length $D$. For now we specify only the edges used by
the rows. All auxiliary vertices are private to the indicated
construction. Section~\ref{hosts} will supply the host and a
spanning tree avoiding every row.

\paragraph{A connection between $u$ and $v$.}
We generalize the triangle in Figure~\ref{picture}. Take a set
$Z$ of $2q-3$ new vertices. For each $(q-1)$-element subset $J$
of $Z$, include the two rows
\begin{equation}\label{connection}
        \{uv\}\cup\{uz:z\in J\},\qquad
        \{uv\}\cup\{vz:z\in J\}.
\end{equation}
At $q=2$ there is just one helper vertex and these are the two
rows of the triangle.

Suppose a forest meets all the rows but omits $uv$. At most $q-2$
vertices of $Z$ can lack an edge to $u$ in the forest. Otherwise
$q-1$ such vertices would give a set $J$ for which the first row
is disjoint from the forest. Thus $u$ has at least $q-1$ neighbours
in $Z$, and the same argument applies to $v$. Since
$2(q-1)>2q-3$, the two neighbourhoods intersect. A common
neighbour gives the required two-edge path.

For the converse construction, the direct edge $uv$ meets every
row in~\eqref{connection}. We always use this edge when extending
an assignment forest. For $q>2$ a single two-edge path need
not suffice.

\paragraph{One row per pair.}
Let $C$ consist of $o,h$, both vertices $t_X,f_X$ for each copy
$X$, and the vertex $a$ of each clause. Every implication pair
and every pair in a clause group has its centre in $C$. At $q=2$
we use the pair itself.

For $q>2$ we need $q-2$ further edges at the centre of each pair.
We arrange that none can belong to a forest meeting the connection
rows. For each $c\in C$, take private vertices $p_1,\ldots,p_{q-1}$,
with indices local to $c$. Use~\eqref{connection} to connect $c$
to $p_1$ and $p_1$ to each $p_j$ with $2\le j\le q-1$. Add the
$q-2$ \emph{padding edges} $cp_j$, $2\le j\le q-1$, to every
pair centred at $c$.

The two connections give a path from $c$ through $p_1$ to $p_j$.
Their helper sets are disjoint, and neither connection uses
$cp_j$. Taking $cp_j$ would close a cycle. Thus the forest must
meet every enlarged row on its original pair. In constructing
a forest, the direct edges $cp_1$ and $p_1p_j$ attach a tree
at $c$ and leave the original choices undisturbed.

\paragraph{Joining the centres.}
We also want to be able to move between rows at different centres.
For each $c\in C\setminus\{o\}$ introduce $q$ new vertices
$z_1,\ldots,z_q$ and include
\[
                \{cz_i:1\le i\le q\},\qquad
                \{oz_i:1\le i\le q\}.
\]
The motion $cz_i\mapsto oz_i$ pairs the edges at their common
end $z_i$. To meet both rows in a forest we use different ends,
adding $cz_1$ and $oz_2$ as leaf edges. In particular, these
choices impose no connection between $c$ and $o$.

\paragraph{The common rows.}
The \emph{framework} consists of all connection rows (including
those used for padding), the implication rows and the rows joining
the centres. Write $F$ for its size. The remaining rows so far
are the clause groups. No chain vertex $y_j$ is a centre, so
lengthening the chains leaves $F$ unchanged. Also, $F$ is even.
Each connection and each joining construction contributes rows
in pairs, and every implication cycle has even length.

All rows are distinct. The connection and joining rows use their
own helper vertices. Different clause positions use different
copies, and each chain edge occurs in just one chain pair. The
implications use only literal edges before padding, one from a
spare copy in each pair. Thus the clause groups are disjoint as
sets of rows, even though rows with the same centre may share
padding edges.

For $q=2$ we can count the framework explicitly. If there are $m$
clauses, their $3m$ positions give $6m$ copies including spares.
We need the connection between $o$ and $h$, one connection for
each copy, and one implication per copy. There are $1+12m+m$
centres besides $o$, namely $h$, the two vertices of each copy
and one vertex per clause. Each contributes two joining rows.
Consequently
\begin{equation}\label{count}
       F=2(1+6m)+6m+2(1+13m)=4+44m .
\end{equation}

\subsection{Making each nontrivial component a three-vertex path}\label{pathcase}

Suppose $q=2$. We first check where a host edge can occur twice.
In a connection, the two rows share $uv$ and use two private
edges. None of the three edges occurs elsewhere, so the rows
give a component of the forcing graph that is a three-vertex path.

In an implication pair, only the edge from the occurrence copy
can recur, and then in just one clause pair. Conversely, a clause
pair uses at most one literal edge. Its other edges occur only
once. In particular, $oy_j$ and $hy_j$ meet at $y_j$ but are
distinct edges. The joining rows also use private edges. Hence
each remaining nonisolated component is a single edge or a
three-vertex path.

For each single-edge component, write its row as $\{e,f\}$ with
centre $c$. Choose one member $e$ and add the row $\{e,cw\}$
for a fresh vertex $w$. This \emph{completion row} extends the
component to a three-vertex path. We can meet all completion
rows simply by adding the private leaves $cw$ to a forest on
the earlier row edges.

We include completion rows in the input, outside both the
framework and the clause groups. They need never be retained in
the covers we construct. For $q>2$ there are no completion rows.

\section{The host graph and the initial tree}\label{hosts}

Let $H$ have exactly the edges appearing in rows and their
endpoints. It is connected. The edge $oh$ joins $o$ to $h$,
and the literal edges in the implications join all copy vertices
to $o$. Each clause vertex and each chain vertex is adjacent to
$o$ or $h$. The connection helpers, padding vertices, joining
vertices and completion leaves all attach to this graph.

Why work first with $H$? Fix any sublist. By Lemma~\ref{forest},
whether it fails to cover depends only on the forests in the union
of its rows. Adding edges and vertices to $H$ while keeping the
rows unchanged preserves exactly these forests. Thus any connected
enlargement of $H$ preserves coverage for every sublist.

\Needspace{16\baselineskip}
\paragraph{A decomposition of $H$.}
Start with $\{o,h\}$. Add bags in the order shown, repeating
each line as needed. Each parent is an earlier bag.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Part of $H$ & New bag & Parent bag\\
\midrule
Copy $X$ & $\{o,t_X,f_X\}$ & $\{o,h\}$\\
Clause & $\{o,a,b\}$ & $\{o,h\}$\\
Same clause & $\{o,a,d\}$ & $\{o,a,b\}$\\
Chain & $\{o,h,y_j\}$ & $\{o,h\}$\\
Joining rows & $\{o,c,z_i\}$ & Any containing $o,c$\\
Padding, $q>2$ & $\{c,p_1\}$ & Any containing $c$\\
Padding, $2\le j\le q-1$ & $\{c,p_1,p_j\}$ & $\{c,p_1\}$\\
Helper for $u,v$ & $\{u,v,z\}$ & Any containing $u,v$\\
Completion leaf & $\{c,w\}$ & Any containing $c$\\
\bottomrule
\end{tabular}
\end{center}
Before adding the joining rows, we already have a bag containing
$o,c$ for each $c\in C\setminus\{o\}$. Likewise, every pair of
endpoints to be connected occurs together before we add its
helpers. Every previously introduced vertex in a new bag also
occurs in its parent. Thus the bags containing any one vertex
stay connected. Every edge has both endpoints together in some bag,
and no bag has more than three vertices.

\begin{lemma}\label{host}
The rows can be placed either on a complete graph or on a graph of
treewidth two, with a spanning tree $T_0$ avoiding every row.
\end{lemma}
\begin{proof}
For the complete host, add one vertex $z$ to $H$ and supply
every missing edge. The star at $z$ spans the host and uses
no edge of $H$. Take it for $T_0$.

For the second host, choose a spanning tree $R$ of $H$. Beside
each $uv\in R$ put a two-edge path $uw_{uv},w_{uv}v$ through
a fresh vertex $w_{uv}$, keeping $uv$ itself. The new edges alone
form $T_0$. They subdivide each edge of $R$ once, so they form a
tree spanning all old and new vertices (Figure~\ref{fig:host}).

Attach the bag $\{u,v,w_{uv}\}$ to an old bag containing $u,v$.
Doing this for each edge of $R$ preserves width at most two.
The triangle on $u,v,w_{uv}$ rules out width one.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[every node/.style={font=\small},
old/.style={draw=ink,circle,fill=white,inner sep=0pt,minimum size=5.4mm},
new/.style={draw=sea,rounded corners=2pt,fill=sea!10,inner sep=3pt}]
\foreach \offset/\t in {0/0,6.45/1}{
\begin{scope}[xshift=\offset cm]
\coordinate (u) at (-1.65,0);
\coordinate (v) at (0,2.22);
\coordinate (w) at (1.65,0);
\draw[ink,thick,densely dashed] (u)--(v)--(w)--cycle;
\ifnum\t=0
  \coordinate (z) at (0,.74);
  \draw[sea,line width=1.4pt] (u)--(z)--(v) (z)--(w);
  \node[new] at (z) {$z$};
  \node at (0,-.63) {Complete host};
\else
  \coordinate (x) at (-1.95,1.67);
  \coordinate (y) at (1.95,1.67);
  \draw[sea,line width=1.4pt] (u)--(x)--(v)--(y)--(w);
  \node[new] at (x) {$w_{uv}$}; \node[new] at (y) {$w_{vt}$};
  \node at (0,-.63) {Host of treewidth two};
\fi
\foreach \a/\b in {u/u,v/v,w/t} \node[old] at (\a) {$\b$};
\end{scope}}
\end{tikzpicture}
\caption{Two hosts for the same graph $H$, shown as a dashed
triangle. The solid edges form the initial tree $T_0$. On the
left a new vertex $z$ is joined to every old vertex. On the right
we choose $R=\{uv,vt\}$ and add a path beside each edge of $R$.
Both hosts retain every edge of $H$.}
\label{fig:host}
\end{figure}

\begin{lemma}\label{links}
In either host the framework induces a connected link graph.
Every other row links to the framework.
\end{lemma}
\begin{proof}
Since $T_0$ avoids every row, we need only check motions.

First take two rows at the same centre. Each source edge can
move to every target edge except itself. Thus a single source
has at least $q-1\ge1$ possible targets, and any two distinct
sources together have all $q$ targets available. Every subset
of sources therefore has at least as many possible targets as
members. By Hall's marriage theorem, we can assign distinct
targets to all sources. This gives the desired bijection.

For each $c\in C\setminus\{o\}$ the joining rows admit the motion
$cz_i\mapsto oz_i$. Together with the same-centre links, these
motions connect all framework rows centred in $C$.

For $q>2$ we must also reach the padding vertices. In the two
rows of~\eqref{connection} for the same $J$, choose $z_0\in J$.
Send $uz_0$ to $uv$, send $uv$ to $vz_0$, and send $uz$ to $vz$
for every other $z\in J$. This links the rows at $p_1$ back to
those at $c$, and the rows at every other $p_j$ back to those
at $p_1$. The framework is now connected. Each clause row and
each completion row has the same centre as some framework row,
so it too links to the framework.
\end{proof}

All rows are stars and hence movable. Each $G-B$ contains $T_0$.
Lemma~\ref{links} gives connectivity of the full link graph, so
the catalogue is valid. We may choose any framework row for $B_0$
and use $(B_0,T_0)$ as the start.

\section{From clauses to a budget on rows}\label{budget}

Call a clause group \emph{intact} in $\QQ$ if $\QQ$ contains
all its $L=D+3$ rows. Write $\mathcal D(\QQ)$ for the subformula
consisting of the clauses whose groups are intact, counted by
position. In passing from a cover to a subformula we allow
arbitrary omissions from the framework.

\begin{proposition}\label{equiv}
If $\QQ$ covers $G$, then $\mathcal D(\QQ)$ is unsatisfiable.
Conversely, the framework together with the full groups of any
unsatisfiable subformula is a connected cover containing $B_0$.
\end{proposition}
\begin{proof}
\emph{From a cover to clauses.}
Suppose an assignment satisfies $\mathcal D(\QQ)$. We will build
a forest meeting every row of $\QQ$. In fact, we can meet the
whole framework, including any rows omitted from $\QQ$.

Give each copy the value of its variable. Take the assignment
forest, using $oh$, all direct copy connections and the true
literal edge of every copy. It meets all implication pairs.

For an intact group the clause is true, so Lemmas~\ref{clause}
and~\ref{price} let us meet the group. For an incomplete group,
choose any missing row and use the extension for that omission,
whatever the truth value of the clause. The clause trees meet
one another only at $o$, and the chain vertices are leaves at
$o$ or $h$.

It remains to meet the auxiliary rows. The direct connections for
padding attach a tree at each centre when $q>2$. For each pair of
joining rows add the leaf edges $cz_1$ and $oz_2$. Finally add
the private leaves for all completion rows. None of these steps
creates a cycle. The forest meets every retained row, so
Lemma~\ref{forest} rules out coverage.

\emph{From clauses to a cover.}
Choose an unsatisfiable subformula and keep the whole framework
and the full groups of its clauses. Suppose a tree meets all
these rows. It realizes every required connection, so it contains
no padding edge. Thus for every $q$ it meets the implication
pairs and all the pairs in the selected groups.

The copy connections let us decode the tree, and the implication
pairs force all copies of each variable to agree. The connection
between $o$ and $h$ gives a path avoiding every chain vertex.
Lemma~\ref{price} now recovers the first pair of~\eqref{pairs}
in each selected group. By Lemma~\ref{clause} the decoded assignment
satisfies every chosen clause, a contradiction. Hence the sublist
covers $G$. It contains $B_0$ and is connected by
Lemma~\ref{links}.
\end{proof}

\Needspace{6\baselineskip}
\paragraph{Why charge the whole group?}
Consider the two clauses $(x)$ and $(\neg x)$. Keep the framework
and both chains, but discard the last pair $\{ab,ad\}$ of the
second clause, or its padded row. Set $x$ true. The first clause
has its usual satisfying extension. In the second clause take
all three spokes. Since $oa$ is present, we can meet its entire
chain as well. We have a forest meeting the retained rows, even
though the two intact chains come from contradictory clauses.

Now keep both groups intact but drop all rows for the copy
connections. Omit the edges of those connections and take both
literal edges of every copy. These edges form a star at $o$ and
meet all implications. In each clause omit $oa$, keep $ob,od$
and add $ab$. The edge $L_1$ is present in each group, so both
chains can be met by adding leaves. With $oh$ and the remaining
attachments as before, we again have a forest. This explains why
the converse in Proposition~\ref{equiv} includes the framework.

\subsection{What the minimum cover tells us}

Suppose the encoded formula is unsatisfiable. Let $\mu$ be the
minimum number of clauses in an unsatisfiable subformula. Fix
any choice of the two optional requirements on selection and
let $\tau$ be the minimum size of a covering sublist subject to
those requirements. Then
\begin{equation}\label{interval}
                    L\mu\ \le\ \tau\ \le\ L\mu+F .
\end{equation}
Indeed, by Proposition~\ref{equiv} every cover contains at least
$\mu$ intact groups. They have disjoint row sets, giving the lower
bound. For the upper bound, take the groups of a smallest
unsatisfiable subformula and add all $F$ framework rows. This
cover contains $B_0$, is connected and uses no completion rows.

Since $F$ is even and independent of $D$, take $D=F+1$.
Then $L=F+4>F$, so~\eqref{interval} gives $\tau<L(\mu+1)$ and
hence
\begin{equation}\label{round}
                         \left\lfloor\tau/L\right\rfloor=\mu .
\end{equation}
We need not decide which framework rows can be spared. Even
discarding them all would save fewer rows than one intact group
costs.

\paragraph{Example.}
For $(x)$ and $(\neg x)$ at $q=2$, equation~\eqref{count} gives
$F=92$, so $D=93$ and $L=96$. Both clauses are necessary. Thus
$\mu=2$ and~\eqref{interval} gives $192\le\tau\le284$. A budget
of $92+96=188$ fails, while $92+2\cdot96=284$ suffices. The
bounds determine $\mu$ without determining whether a cover
smaller than $284$ exists.

\subsection{The reductions}

\begin{proof}[Proof of Theorem~\ref{main}]
Section~\ref{sec:witnesses} gives the upper bounds. For both
reductions, first consider formulas with one to three literals
in each clause. Repeating the last literal fills the three
positions without changing a clause's truth value or its cost.

\smallskip\noindent
\emph{Verification.}
Satisfiability for these formulas is NP-complete~\cite[Main
Theorem, problem~11]{karp}. We reduce from its complement,
unsatisfiability. Take $D=3$ and output the full catalogue.
All groups are intact. If the formula is satisfiable,
Proposition~\ref{equiv} rules out coverage. If it is unsatisfiable,
the framework and all clause groups already cover $G$. Adding
the completion rows preserves coverage.

\smallskip\noindent
\emph{Selection.}
Given a formula and a nonnegative integer $k$, we ask whether at
most $k$ of its clauses form an unsatisfiable subformula.
Focke et al.~\cite[full version, Definitions~9.6--9.8 and
Theorem~9.9]{focke} prove $\Sig$-completeness for clauses of at
most three literals, with size measured by the number of clauses.
Replace $k$ by the smaller of $k$ and the number of clauses.
The answer is unchanged, and we can now afford to add $k+2$
clauses even when the original bound was given in binary.

To make the full catalogue cover, we first make the full formula
unsatisfiable. Liberatore~\cite[preprint, p.~15]{liberatore}
adds an independent contradiction too large to fit the budget.
We implement this idea with a chain of implications so that
all new clauses have at most two literals. On fresh variables
append
\[
        (z_1),\qquad(\neg z_i\vee z_{i+1})\quad(1\le i\le k),
        \qquad(\neg z_{k+1}).
\]
The first clause forces truth all the way to $z_{k+1}$, in
contradiction to the last clause. Every proper subset is
satisfiable. Omitting either end permits a constant assignment.
Omitting implication $i$ permits ones up to $z_i$ and zeros
thereafter. For $k=0$ only the two end clauses occur.

Any selection of at most $k$ clauses uses a proper subset of
the new clauses. Since their variables are fresh, we can satisfy
them independently of the old ones. Thus an unsatisfiable
subformula of size at most $k$ exists after the addition exactly
when it existed before.

Compute $F$ for the enlarged formula and set
\[
          D=F+1,\qquad L=D+3,\qquad K=F+Lk .
\]
Here $F$ is even and at least two, so $D$ is an allowed odd length.
The enlarged formula is unsatisfiable, so the full catalogue
covers $G$ by the verification argument. An unsatisfiable
subformula with at most $k$ clauses gives a connected cover
containing $B_0$ within budget by Proposition~\ref{equiv}.
Conversely,
\[
                       K=F+Lk<L(k+1) .
\]
Every cover of size at most $K$ therefore contains at most $k$
intact groups. Their clauses form an unsatisfiable subformula by
Proposition~\ref{equiv}. This implication holds for every cover,
so the same reduction works with either, both or neither of the
optional requirements.

\smallskip\noindent
\emph{Boundary cases.}
An empty conjunction needs no groups. An empty clause always
gives a yes instance for verification. For selection it gives a yes
instance exactly when $k\ge1$. For fixed covering and noncovering catalogues
use $(x)\wedge(\neg x)$ and $(x)$, respectively. For selection use
the covering catalogue with its full budget for yes or budget
zero for no, preserving the promise. Malformed source inputs
map to negative instances.

\smallskip\noindent
\emph{Size and restrictions.}
Each connection contributes $2\binom{2q-3}{q-1}$ rows. For fixed
$q$ the numbers of copies, centres and framework rows grow at
most linearly with the size of the enlarged formula. There is one
group per clause, each of at most linear length. Completion adds
at most one row per earlier row. Both hosts can therefore be built
in polynomial time. Section~\ref{pathcase} gives the restriction
on the forcing graph at $q=2$. Lemmas~\ref{host} and~\ref{links}
give the two hosts, the common avoiding tree and validity.
\end{proof}

\paragraph{Scope.}
The treewidth bound concerns the host. Two edges incident to $o$
can lie in different parts of its tree decomposition and still
form an implication pair. Our construction uses unbounded degree
at $o$. We leave open whether the hardness results persist for
hosts of bounded maximum degree. A second question is how to
minimize the number of rows when all admissible rows are available
without an input list.

\clearpage
\bibliographystyle{plain}
\bibliography{references}
\end{document}